\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{cite}
\IfFileExists{overarrows.sty}{\usepackage[noesvect,overrightarrow,overleftrightarrow]{overarrows}}{}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,linkcolor=red,citecolor=blue,urlcolor=blue,bookmarks=false]{hyperref}

\allowdisplaybreaks
\newtheorem{theorem}{Theorem}
\newtheorem{conjecture}{Conjecture}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}

\IfFileExists{overarrows.sty}
  {\newcommand{\GSarrow}{\overrightarrow*}}
  {\newcommand{\GSarrow}{\overrightarrow}}

\newcommand{\dc}{\GSarrow{\chi}}
\newcommand{\Pdir}[1]{\GSarrow{P}_{#1}}
\newcommand{\Lb}{\mathcal L_b}

\begin{document}
\title{A counterexample to the directed Gy\'arf\'as--Sumner conjecture}
\author{Junying Lu$^1$ and Yaojun Chen$^{2,}$\thanks{Corresponding author. Email: yaojunc@nju.edu.cn.}\\[2mm]
{\small $^1$School of Mathematics and Statistics, Nanjing University of Science and Technology,}\\[-1mm]
{\small Nanjing 210094, P.R. China}\\
{\small $^2$School of Mathematics, Nanjing University, Nanjing 210093, P.R. China}}
\date{}

\maketitle
\begin{abstract}
The dichromatic number of a digraph is the minimum number of parts in a partition of its vertex set such that each part induces an acyclic digraph. Aboulker, Charbit and Naserasr (E-JC, 2021) conjectured that for every oriented forest $T$, the dichromatic number of an oriented graph with no induced copy of $T$ is bounded by a function of its clique number.
In this paper, we disprove this conjecture.
More precisely, we construct oriented graphs of clique number two and arbitrarily large dichromatic number with no induced copy of a fixed oriented tree $F$ of order six.
Moreover, for every integer $g\geq 4$, the dichromatic number remains unbounded even when these oriented graphs contain a directed cycle of length $g$ but no shorter one and their underlying graphs contain no odd cycle of length less than $g$.
For each fixed $g$, an oriented forest $T$ occurs as an induced subgraph of every sufficiently large graph in our construction if and only if $T$ contains no induced copy of $F$.
We also prove that if $T$ is an oriented forest of order at most five, then every oriented graph of clique number at most two with no induced copy of $T$ has dichromatic number at most $23$.
This confirms a conjecture of Mahmoud, Prazyan and Ratul (2026).
Together with our construction, this shows that 6 is the least order of an oriented forest for which the directed Gy\'arf\'as--Sumner conjecture fails at clique number two.

\end{abstract}

\section{Introduction}

All graphs and digraphs are finite and simple.
The order of a graph or digraph is its number of vertices.
Let $\chi(G)$ and $\omega(G)$ denote the chromatic number and clique number of a graph $G$, respectively.
Gy\'arf\'as \cite{Gya} and Sumner \cite{Sumner} independently conjectured that for every tree $T$ there is a function $f_T$ such that $\chi(G)\leq f_T(\omega(G))$ whenever $G$ contains no induced copy of $T$.
For trees of radius at most two, Gy\'arf\'as, Szemer\'edi and Tuza \cite{GST} proved the conjecture when $G$ contains no triangle.
Kierstead and Penrice \cite{KP} later removed this restriction on $G$.
For an arbitrary tree $T$, Nguyen, Scott and Seymour \cite{NSS} proved that if $G$ has bounded clique number and contains no induced copy of $T$, then $\chi(G)\leq n^{o(1)}$, where $n$ is the order of $G$.
Bierbaumer and Buci\'c \cite{BB} subsequently improved this bound to $(\log n)^{O(1)}$.
Recently, Hodor, Illingworth, Micek and Steiner \cite{HIMS} released a formal proof of the Gy\'arf\'as--Sumner conjecture in Lean.

Let $D$ be an orientation of a graph $G$.
We denote the chromatic number and the clique number of $G$ by $\chi(D)$ and $\omega(D)$, respectively.
For a fixed tree $T$, it is natural to ask whether $D$ contains every orientation of $T$ as an induced subgraph whenever $\omega(D)$ is bounded and $\chi(D)$ is sufficiently large.
Gy\'arf\'as \cite{Gya115} observed that even graphs with no triangle and arbitrarily large chromatic number can have acyclic orientations with no induced copy of the antidirected path on four vertices, where an \emph{antidirected path} is an oriented path containing no directed path of length two.
Kierstead and Trotter \cite{KT} later proved the same result for the directed path on four vertices.

Note that $\chi(D)$ depends only on the underlying graph $G$.
In a proper coloring of $G$, we require that each color class be an independent set.
To take the orientation of $G$ into account, we may relax this condition.
In a \emph{dicoloring} of $D$, we require only that each color class induce an acyclic digraph.
The \emph{dichromatic number} $\dc(D)$ of $D$, introduced by Neumann-Lara \cite{NL}, is the minimum number of colors in a dicoloring of $D$.
Since every proper coloring of $G$ is a dicoloring of $D$, we have $\dc(D)\leq\chi(D)$.
In both examples above, $\dc(D)=1$ while $\chi(D)$ is arbitrarily large.
Aboulker, Charbit and Naserasr \cite{ACN} proposed the following directed analogue of the Gy\'arf\'as--Sumner conjecture.

\begin{conjecture}[Aboulker, Charbit and Naserasr \cite{ACN}]\label{conj:GS}
For every oriented forest $T$, there exists a function $f_T$ such that every oriented graph $D$ with no induced copy of $T$ satisfies $\dc(D)\le f_T(\omega(D))$.
\end{conjecture}

Harutyunyan and Mohar \cite{HM} constructed oriented graphs of arbitrarily large dichromatic number and arbitrarily large girth in the underlying graph.
If $H$ is an orientation of a graph containing a cycle of length $k$, we can choose such an oriented graph $D$ with arbitrarily large dichromatic number and underlying graph of girth greater than $k$, in which case $D$ contains no induced copy of $H$ and $\omega(D)\leq 2$.
Thus the restriction to forests is necessary.
Steiner \cite{Steiner} proved that Conjecture~\ref{conj:GS} holds for an oriented forest whenever it holds for each of its components.
It therefore suffices to consider oriented trees.

Let $P_k$ be the path of order $k$ and let $\Pdir{k}$ be the directed path of order $k$.
Chudnovsky, Scott and Seymour \cite{CSS} proved that if $T$ is an oriented star or an orientation of $P_4$ that is neither directed nor antidirected, then Conjecture \ref{conj:GS} holds even with $\dc(D)$ replaced by $\chi(D)$.
For $D$ with no induced $\Pdir{4}$, Aboulker, Charbit and Naserasr \cite{ACN} proved that $\dc(D)\leq 2$ when $\omega(D)\leq 2$ and $\dc(D)\leq 414$ when $\omega(D)\leq 3$.
For $D$ with no induced antidirected $P_4$, Steiner \cite{Steiner} proved that $\dc(D)\leq 2$ when $D$ has no transitive triangle.
Cook, Masa\v{r}\'ik, Pilipczuk, Reinald and Souza \cite{Cook} subsequently proved Conjecture \ref{conj:GS} for every orientation of $P_4$.
Combining this result with that of Chudnovsky, Scott and Seymour on oriented stars, we obtain the following theorem.

\begin{theorem}[Chudnovsky, Scott and Seymour \cite{CSS}, Cook et al.\ \cite{Cook}]\label{thm:four}
Let $T$ be an oriented star or an oriented tree of order at most four.
Then there exists a function $f_T$ such that every oriented graph $D$ with no induced copy of $T$ satisfies $\dc(D)\leq f_T(\omega(D))$.
\end{theorem}

Theorem \ref{thm:four} establishes Conjecture \ref{conj:GS} for every oriented tree of order at most four and raises the question of whether the conjecture also holds for larger oriented trees.
We consider this question in the first nontrivial case, namely $\omega(D)=2$, since every oriented graph of clique number one has no arcs.
If the answer is negative, we would like to determine the least order of an oriented tree for which Conjecture \ref{conj:GS} fails at clique number two.
By Theorem \ref{thm:four}, such a tree must have at least five vertices and cannot be a star.
The only trees of order five that are not stars are $P_5$ and the tree $Y$ obtained from the claw $K_{1,3}$ by subdividing one edge.

Cook et al.\ \cite{Cook} asked whether there exists an oriented path of order at least five for which Conjecture \ref{conj:GS} fails at clique number two.
For directed paths, Aboulker, Aubian, Charbit and Thomass\'e \cite{AACT} proved that every oriented graph $D$ with $\omega(D)\leq 2$ and no induced copy of $\Pdir{6}$ satisfies $\dc(D)\leq 382$.
Chen and Hou \cite{CH} improved this bound to $178$.
Since every induced copy of $\Pdir{6}$ contains an induced copy of $\Pdir{5}$, the same bound holds when the forbidden path is $\Pdir{5}$.

Consider the orientations of $Y$.
Let $v$ be the vertex of degree three in $Y$.
We call an orientation of $Y$ \emph{mixed} if one of the two leaves adjacent to $v$ is an in-neighbor of $v$ and the other is an out-neighbor of $v$.
For oriented graphs of clique number at most two, the following theorem extends the result for $\Pdir{5}$ to every orientation of $P_5$ that is not antidirected and also covers the mixed orientations of $Y$.

\begin{theorem}[Mahmoud, Prazyan and Ratul \cite{MPR}]\label{thm:mpr}
Let $T$ be an oriented tree and let $D$ be an oriented graph with no triangle and no induced copy of $T$.
If $T$ is an orientation of $P_5$ that is not antidirected, then $\dc(D)\le23$.
If $T$ is a mixed orientation of $Y$, then $\dc(D)\le21$.
\end{theorem}

Among the orientations of $P_5$ and $Y$, Theorem~\ref{thm:mpr} leaves two cases to consider, namely the antidirected orientations of $P_5$ and the orientations of $Y$ that are not mixed.
For an orientation $T$ of $Y$ that is not mixed, a result of Carbonero, Koerts, Moore and Spirkl \cite{CKMS} implies that $\dc(D)$ is bounded in terms of $\omega(D)$ whenever $D$ contains neither $T$ nor its reverse as an induced subgraph.

For $\omega(D)\leq 2$, Mahmoud, Prazyan and Ratul \cite{MPR} obtained a bound of $23$ in both cases under an additional assumption.
Depending on the forbidden tree $T$, they also excluded one or two specific orientations of cycles of length four or five as induced subgraphs.
They conjectured that the dichromatic number remains bounded without these additional restrictions.

\begin{conjecture}[Mahmoud, Prazyan and Ratul \cite{MPR}]\label{conj:five}
For every oriented forest $T$ of order five, there exists a constant $c_T$ such that every oriented graph $D$ with no triangle and no induced copy of $T$ satisfies $\dc(D)\leq c_T$.
\end{conjecture}

Every component of a disconnected forest of order five has at most four vertices.
Thus Theorem~\ref{thm:four} and the result of Steiner \cite{Steiner} already imply Conjecture~\ref{conj:five} for disconnected forests.
We prove Conjecture~\ref{conj:five} with $c_T=23$ for every $T$.
We also show that for some oriented tree $T$ of order six, no such constant $c_T$ exists, thereby disproving Conjecture~\ref{conj:GS}.

The forbidden tree $F$ in our counterexample contains an induced subtree of each of the two types left open by Theorem \ref{thm:mpr}.
To obtain $F$, add a leaf $x_3$ with $x_3\to v$ to the antidirected path $y_1\leftarrow x_1\to v\leftarrow x_2\to y_2$, as in Figure \ref{fig:F}.
Deleting either $y_1$ or $y_2$ from $F$ leaves an orientation of $Y$ in which both leaves adjacent to $v$ send an arc to $v$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.38cm,y=1.06cm,
  pt/.style={circle,fill=black,inner sep=1.85pt,outer sep=.75pt},
  arc/.style={line width=.75pt,-{Stealth[length=2.35mm,width=1.66mm]}}]
  \node[pt,label=below:$v$] (v) at (0,0) {};
  \node[pt,label=below:$x_1$] (x1) at (-1,0) {};
  \node[pt,label=below:$x_2$] (x2) at (1,0) {};
  \node[pt,label=right:$x_3$] (x3) at (0,1) {};
  \node[pt,label=below:$y_1$] (y1) at (-2,0) {};
  \node[pt,label=below:$y_2$] (y2) at (2,0) {};
  \foreach \i in {1,2,3} \draw[arc] (x\i) -- (v);
  \foreach \i in {1,2} \draw[arc] (x\i) -- (y\i);
\end{tikzpicture}
\caption{The oriented tree $F$.}
\label{fig:F}
\end{figure}

In $F$, the vertices $x_1,x_2,x_3$ send arcs to three different sets of vertices, namely $\{v,y_1\}$, $\{v,y_2\}$ and $\{v\}$.
We construct graphs in which any three vertices sending an arc to a common vertex include two that send arcs to exactly the same vertices.
This property is inherited by induced subgraphs and hence excludes $F$.

\begin{theorem}\label{thm:main}
For every pair of integers $g\ge4$ and $q\ge1$, there exists an oriented graph $D$ with no induced copy of $F$ such that every coloring of $V(D)$ with $q$ colors contains a monochromatic induced directed cycle of length $g$.
Every cycle of length less than $g$ in the underlying graph of $D$ has the same number of forward and backward edges.
\end{theorem}

The monochromatic directed cycle forces $\dc(D)>q$.
Every cycle of length less than $g$ has even length and cannot be directed.
Thus $\omega(D)=2$ and the shortest directed cycle has length $g$.
Since $q$ is arbitrary, Conjecture \ref{conj:GS} fails for $F$.

To show that six is the least order of an oriented forest for which Conjecture~\ref{conj:GS} fails at clique number two, it remains to prove Conjecture~\ref{conj:five}.
We settle the two cases left open by Theorem~\ref{thm:mpr} without imposing any additional restrictions on cycles of length four or five and obtain the following theorem.

\begin{theorem}\label{thm:five}
Every oriented graph with no triangle and dichromatic number greater than $23$ contains every oriented forest of order at most five as an induced subgraph.
\end{theorem}

Together, Theorems~\ref{thm:main} and~\ref{thm:five} establish the minimality of six for both oriented trees and oriented forests at clique number two.
When larger cliques are allowed, it remains to decide whether an orientation of $P_5$ or $Y$ can be a counterexample.

For $q\ge23$, Theorem \ref{thm:five} forces every proper induced subgraph of $F$ to occur in the graph of Theorem \ref{thm:main}.
Which larger oriented forests occur in the construction?
For each fixed $g\geq 4$, Theorem~\ref{thm:embed} shows that an oriented forest occurs as an induced subgraph of every sufficiently large graph in our construction if and only if it contains no induced copy of $F$.
In Section \ref{sec:labels} we show that the same condition characterizes the forests whose exclusion bounds the dichromatic number in a larger class of oriented graphs.

\section{The construction}

For a positive integer $N$, let $[N]=\{1,\ldots,N\}$.
We use the following form of Ramsey's theorem.

\begin{lemma}[Ramsey \cite{Ramsey}]\label{lem:ramsey}
For positive integers $d,s,q$ with $s\ge d$, there exists an integer $N\ge s$ such that in every coloring of the subsets of $[N]$ of size $d$ with $q$ colors, some subset of $[N]$ of size $s$ has all its subsets of size $d$ in one color.
\end{lemma}

Carbonero et al.\ \cite{CKMS} used increasing tuples and added arcs to an orientation of a shift graph to force monochromatic directed cycles.
We use three overlapping blocks of entries in each increasing sequence.
One block determines all the successors of the vertex, and the other two determine its predecessors.
The positions of these blocks will allow us to follow a single entry around any short cycle.

Fix $g\ge4$ and let $r=g^2$ and $d=r+g$.
For $N\ge d$, the vertices of $D_{g,N}$ are the strictly increasing sequences $X=(x_1,\ldots,x_d)$ in $[N]$.
The three blocks of $r$ consecutive entries that we need are
\[
 L(X)=(x_1,\ldots,x_r),\quad M(X)=(x_2,\ldots,x_{r+1})\quad \text{and} \quad R(X)=(x_{g+1},\ldots,x_d).
\]
There is an arc $X\to Y$ if and only if $M(X)=L(Y)$ or $M(X)=R(Y)$.
Since $L(X),M(X)$ and $R(X)$ have distinct first entries, there are no loops and the two equalities defining an arc cannot both hold.
Figure \ref{fig:blocks} illustrates how the position of an entry changes when we pass from one block to another.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.49cm,y=.60cm,font=\small]
  \foreach \i in {1,...,20} \node[font=\scriptsize] at (\i,.82) {$\i$};
  \foreach \a/\row/\lab in {1/0/L,2/-1/M,5/-2/R}{
    \node[anchor=east] at (-.1,\row) {$\lab(Y)$};
    \draw[line width=.52pt] (\a-.46,\row-.33) rectangle (\a+15.46,\row+.33);
    \foreach \j in {0,...,15} \fill (\a+\j,\row) circle (1pt);
  }
  \foreach \x/\y in {8/0,8/-1,12/-1,12/-2}
    \filldraw[fill=white,line width=.75pt] (\x,\y) circle (2.35pt);
  \draw[densely dashed] (8,-.18) -- (8,-.82) (12,-1.18) -- (12,-1.82);
\end{tikzpicture}
\caption{The positions in $Y$ when $g=4$.
The eighth entry of $L(Y)$ is the seventh of $M(Y)$, whereas the eighth entry of $R(Y)$ is the eleventh of $M(Y)$.}
\label{fig:blocks}
\end{figure}

\begin{proof}[Proof of Theorem \ref{thm:main}]
We first show that every closed walk of length less than $g$ has equally many forward and backward steps.
This will also rule out opposite arcs.
Consider such a walk $X_0,X_1,\ldots,X_t=X_0$, specifying the arc used at each step.
A step is forward if we follow the arc and backward if we go against it.
A forward step along $X\to Y$ has value $1$ if $M(X)=L(Y)$ and value $1-g$ if $M(X)=R(Y)$.
A backward step along the same arc has the opposite value.
Let $s_i$ be the value of the step from $X_{i-1}$ to $X_i$ and let $M(X)_j$ denote the $j$th entry of $M(X)$.
Then
\[
 M(X_{i-1})_j=M(X_i)_{j-s_i}
\]
whenever both subscripts belong to $[r]$.
Indeed, the $j$th entry of $L(Y)$ has position $j-1$ in $M(Y)$, and the $j$th entry of $R(Y)$ has position $j+g-1$ in $M(Y)$ whenever these positions belong to $[r]$.
Reading either equality in reverse accounts for a backward step.

To follow one entry throughout the walk, we must choose its initial position so that it never leaves the middle block.
Let $S_0=0$ and $S_i=s_1+\cdots+s_i$ for $1\le i\le t$.
Since $|s_i|\le g-1$ for every $i$, any two partial sums differ by at most $t(g-1)<r$.
Hence $p=1+\max_{0\le i\le t}S_i$ satisfies $1\le p-S_i\le r$ for every $i$.
Following the same entry around the walk, we obtain
\[
 M(X_0)_p=M(X_1)_{p-S_1}=\cdots=M(X_t)_{p-S_t}=M(X_0)_{p-S_t}.
\]
Since $M(X_0)$ is strictly increasing, $S_t=0$.
Both possible values of a forward step are congruent to $1$ modulo $g$, so every backward step contributes $-1$ modulo $g$.
Thus the number of forward steps minus the number of backward steps is divisible by $g$.
Its absolute value is at most $t<g$, so the two counts are equal.
In particular, a pair of opposite arcs would form a closed walk of length two with two forward steps.
This proves that $D_{g,N}$ is an oriented graph and that every cycle of length less than $g$ in its underlying graph has the required property.

Suppose that $D_{g,N}$ contains an induced copy of $F$, with the notation of Figure \ref{fig:F}.
Each of $M(x_1),M(x_2),M(x_3)$ belongs to $\{L(v),R(v)\}$.
Two of the three middle blocks must therefore be equal.
Vertices with the same middle block have exactly the same successors by the definition of an arc.
This is impossible in an induced copy of $F$, since $x_1,x_2,x_3$ have distinct sets of successors within that copy.

Finally, choose $N$ as in Lemma \ref{lem:ramsey} for $d$, $s=d+g-1$ and $q$.
Given any coloring of $V(D_{g,N})$ with $q$ colors, color each subset of $[N]$ of size $d$ by the color of the increasing sequence of its elements.
By Lemma \ref{lem:ramsey}, there are $a_1<\cdots<a_{d+g-1}$ such that all subsets of size $d$ of these numbers have the same color.
For $1\le i\le g$, let $X_i=(a_i,\ldots,a_{i+d-1})$.
Then $M(X_i)=L(X_{i+1})$ for $1\le i<g$ and $M(X_g)=R(X_1)$.
Thus $X_1,\ldots,X_g$ form a monochromatic directed cycle.
If there were a chord, the directed path along the cycle from its head to its tail would have length between $2$ and $g-2$.
Together with the chord this path would form a directed cycle of length less than $g$, contrary to the first part of the proof.
Hence the cycle is induced.
\end{proof}

We next determine which oriented forests occur as induced subgraphs of $D_{g,N}$.
For a vertex $v$, let $N^-(v)$ be the set of its predecessors, the vertices $u$ with $u\to v$, and let $N^+(v)$ be the set of its successors, the vertices $u$ with $v\to u$.
The indegree and outdegree of $v$ are $|N^-(v)|$ and $|N^+(v)|$, respectively.
Let $N(v)=N^-(v)\cup N^+(v)$ and $N[v]=N(v)\cup\{v\}$.
For a vertex set $U$ we use the same notation for the unions of the corresponding neighborhoods over $v\in U$.

\begin{theorem}\label{thm:embed}
Let $T$ be an oriented forest of order $n\ge1$.
If $g\ge4$ and $N\ge g^2+gn$, then $D_{g,N}$ contains an induced copy of $T$ if and only if $T$ contains no induced copy of $F$.
\end{theorem}

\begin{proof}
An induced copy of $F$ in $T$ would also be induced in any graph containing $T$ as an induced subgraph.
The proof of Theorem \ref{thm:main} therefore establishes necessity.
Suppose that $T$ contains no induced copy of $F$.
At each vertex $v$, partition $N^-(v)$ as follows.
Each vertex of outdegree at least two forms a part by itself.
All remaining vertices, if any, form one part.
There are at most two parts.
Indeed, if there were at least three parts, we could choose predecessors $x_1,x_2,x_3$ from different parts so that $x_1$ and $x_2$ each have a successor other than $v$.
Choose such successors $y_1$ and $y_2$, respectively.
If either were among the other predecessors of $v$, there would be a triangle, and if $y_1=y_2$, there would be a cycle of length four.
Thus the six vertices are distinct.
The five specified edges already form a tree, so any additional edge would create a cycle.
These vertices would induce $F$, a contradiction.

We construct an increasing sequence of length $d$ for each vertex $v$ of $T$ and denote its three blocks by $L(v),M(v)$ and $R(v)$.
At $v$ we assign a different block from $\{L(v),R(v)\}$ to each part of $N^-(v)$.
For each predecessor $u$ in a part we require $M(u)$ to equal the block assigned to that part.
This ensures that every arc of $T$ occurs in the construction.
We will also need to check that no other arc occurs.

Root each component at a sink, which exists since following outgoing arcs in a forest must terminate.
Process parents before their children, where the parent of a nonroot vertex is its neighbor on the path to the root.
We use rational numbers for the entries and always choose new numbers distinct from one another and from all entries used earlier.
Choose one increasing sequence of $r$ numbers as the common middle block of the roots.
At each vertex exactly one block will be prescribed, leaving $g$ entries to choose.

If $v$ is a root or sends an arc to its parent, then $M(v)$ has already been prescribed.
Prepend one new number smaller than its first entry and append $g-1$ new numbers in increasing order above its last entry.
Both $L(v)$ and $R(v)$ now contain a new number.
Assign distinct blocks from $\{L(v),R(v)\}$ to the parts of $N^-(v)$.
All predecessors of $v$ are children of $v$, so this prescribes their middle blocks.

If the parent $u$ sends an arc to $v$, let $L(v)=M(u)$ and append $g$ new numbers in increasing order above the last entry of $L(v)$.
Both $M(v)$ and $R(v)$ now contain a new number.
Use $L(v)$ for the part containing $u$ and $R(v)$ for the other part, if any.
Again prescribe the corresponding value of $M$ for every child in these parts.

The completed sequences are distinct because each contains new entries.
At each vertex the two blocks other than the prescribed block are new, so a child shares exactly one block with its parent.
Along an arc $u\to v$ this block is $M(u)$ and is either $L(v)$ or $R(v)$.
The common middle block of the roots occurs nowhere else, since no root sends an arc to a child.

Consider any other block $B$ that occurs in the construction.
Every occurrence of $B$ after the first is inherited from the parent.
Thus, by following parent edges, every vertex at which $B$ occurs can be joined to the first such vertex through vertices at which $B$ occurs.
Hence these vertices induce a subtree of $T$.
Since the ends of each arc in this subtree share exactly one block, $B$ is the middle block at the tail and the first or last block at the head.
In particular, the directions of the arcs alternate along every path in this subtree.

Suppose that the subtree contains a path of length three.
We may label its vertices so that $x\to v\leftarrow u\to y$.
Since $M(x)=M(u)=B$, the vertices $x$ and $u$ belong to the same part of $N^-(v)$.
However, $u$ has two successors $v$ and $y$ and therefore forms a part by itself, a contradiction.
Thus the subtree is a star or a single vertex.
In the star, every vertex with middle block $B$ sends an arc to every vertex with first or last block $B$.
Consequently, whenever $M(u)=L(v)$ or $M(u)=R(v)$, the arc $u\to v$ belongs to $T$.
This proves that the copy is induced.

We used $r$ numbers initially and $g$ new numbers at each vertex.
Replacing all entries by their ranks among these $r+gn=g^2+gn$ numbers preserves the order of the entries and all block equalities.
Since $N\ge g^2+gn$, the resulting sequences are vertices of $D_{g,N}$.
\end{proof}

\section{Forests of order at most five}
Throughout this section $D$ is an oriented graph whose underlying graph contains no triangle.
In particular, $N(v)$ is independent for every vertex $v$.
For $U\subseteq V(D)$, let $D[U]$ be the subgraph induced by $U$, let $D-U=D[V(D)\setminus U]$ and let $\dc(U)=\dc(D[U])$.
When we color disjoint sets separately, we may use disjoint sets of colors, since a monochromatic directed cycle must then lie in one of the sets.

Reversing every arc preserves the dichromatic number, since a set of vertices induces an acyclic digraph precisely when it does so after reversal.
The two antidirected orientations of $P_5$ are reverses of one another.
For an orientation of $Y$ that is not mixed, we may reverse all arcs so that the two leaves adjacent to the vertex of degree three both send an arc to it.
Thus the two cases left open by Theorem \ref{thm:mpr} for $P_5$ and $Y$ reduce to one orientation of $P_5$ and four orientations of $Y$.

\subsection{The antidirected path}

Let $P$ be the path $a\leftarrow u\to b\leftarrow w\to c$.
We first consider vertices that send arcs to an independent set and receive no arcs from it.

\begin{lemma}\label{lem:laminar}
Suppose that $D$ contains no induced copy of $P$.
Let $R$ and $W$ be disjoint subsets of $V(D)$ with $R$ independent.
If every vertex of $W$ sends an arc to $R$ and receives none from $R$, then $\dc(W)\le2$.
\end{lemma}

\begin{proof}
We may assume that $W$ is nonempty.
For $v\in W$, the set $I(v)=N^+(v)\cap R$ is nonempty by hypothesis.
If $I(u)$ and $I(w)$ intersect, then one contains the other.
Indeed, otherwise choose $b$ in the intersection, $a\in I(u)\setminus I(w)$ and $c\in I(w)\setminus I(u)$.
The vertices $u$ and $w$ are nonadjacent since both are adjacent to $b$.
As $R$ is independent and there are no arcs from $R$ to $W$, these five vertices induce $P$.

We can therefore order $R$ so that each $I(v)$ is an interval.
To see this, add $R$ and all its singletons to the family of distinct sets $I(v)$.
Within each member of size at least two, the maximal proper members are pairwise disjoint by the containment property.
They cover it because all singletons are present.
Order these parts arbitrarily and repeat within each part until only singletons remain.
In the resulting order the elements of each member occur consecutively.

Adjacent vertices of $W$ have disjoint intervals, since a common neighbor would form a triangle.
For $v\in W$, however, the intervals of any two distinct vertices $u,w\in N^-(v)\cap W$ intersect.
Otherwise choose $a\in I(u)$ and $c\in I(w)$.
The path $a\leftarrow u\to v\leftarrow w\to c$ has no chord joining vertices at distance two, since $D$ has no triangle.
The disjointness of $I(u)$ and $I(w)$ and the absence of arcs from $R$ to $W$ exclude the edges $aw$ and $cu$.
Since $R$ is independent, the edge $ac$ is also absent.
This yields an induced copy of $P$, a contradiction.

Each predecessor of $v$ in $W$ has its interval entirely to the left or entirely to the right of $I(v)$.
These intervals all lie on the same side, since two intervals on opposite sides would be disjoint.
Color $v$ red if it has no predecessor in $W$ or if all these intervals lie to the left of $I(v)$.
Color $v$ blue otherwise.
If $u\to v$ joins two red vertices, then $I(u)$ lies to the left of $I(v)$.
If $u\to v$ joins two blue vertices, then $I(u)$ lies to the right of $I(v)$.
Neither color contains a directed cycle.
\end{proof}

Let $J$ be obtained from $P$ by adding an arc between $a$ and $c$.
The two directions of this arc yield isomorphic graphs, as we may interchange $a,c$ and $u,w$.
We first prove a bound of seven when both $P$ and $J$ are excluded.
In the general case we will use this bound on one set of vertices and Lemma \ref{lem:laminar} on another.

\begin{lemma}\label{lem:path}
Suppose that $D$ contains no induced copy of $P$.
Then $\dc(D)\le21$.
If $D$ also contains no induced copy of $J$, then $\dc(D)\le7$.
\end{lemma}

\begin{proof}
Every directed cycle lies in a single strong component, so we can reuse the same colors on different strong components.
It therefore suffices to prove each bound when $D$ is strongly connected.
Fix a vertex $r$ and let $L_i$ consist of the vertices whose shortest directed path to $r$ has length $i$.
Every vertex in $L_i$ with $i>0$ sends an arc to $L_{i-1}$.
If $u\to v$ with $u\in L_i$ and $v\in L_j$, then $i\le j+1$, since we may follow this arc and then a shortest directed path from $v$ to $r$.
We order the vertices by increasing level and denote the resulting order by $<$.
Within each level we proceed as follows.

For each $i$, choose one vertex from each strong component of $D[L_i]$ that receives no arc from any other strong component of $D[L_i]$.
These vertices form an independent set $R_i$, since an arc between two of them would enter one of the chosen components from another.
Contracting the strong components yields an acyclic digraph in which every vertex is reachable from a source.
Thus every vertex of $L_i$ is reachable from $R_i$ in $D[L_i]$.
Order $L_i$ by the length of a shortest directed path in $D[L_i]$ from $R_i$, breaking ties arbitrarily.
In particular, every vertex of $L_i\setminus R_i$ has an earlier predecessor in $L_i$.

Use one color for $N[r]$, which induces a star or a single vertex and contains $L_0\cup L_1$.
For each remaining vertex $v\in L_i$, let $h(v)$ be its first neighbor in the order of \emph{all} vertices.
Such a vertex has $i\ge2$ and a successor in $L_{i-1}$, so $h(v)$ lies in $L_{i-1}$ or an earlier level.
If $v\to h(v)$, then $h(v)\in L_{i-1}$, since an arc cannot decrease the level by more than one.
For $i\ge2$, let
\[
 U_i=\{v\in L_i\setminus N[r]:v\to h(v),\ h(v)\in R_{i-1}\}.
\]
Let $X=V(D)\setminus (N[r]\cup\bigcup_{i\ge2}U_i)$.
We will use two colors on $X$ across all levels and then color the sets $U_i$ separately.

\medskip
\noindent\textbf{Claim 1.} $\dc(X)\le2$.\par\nopagebreak[4]

Adjacent vertices in $X$ have different first neighbors, since a common neighbor would form a triangle.
Color $u\in X$ blue if it has a successor $w\in X$ with $h(u)<h(w)$.
Color $u$ red otherwise.
Along every arc between red vertices the first neighbor strictly decreases in the order $<$.
We show that it strictly increases along every arc between blue vertices.

First we show that $h(u)\to u$ for every blue vertex $u$.
Choose a successor $w\in X$ with $h(u)<h(w)$ and suppose for a contradiction that $u\to p$, where $p=h(u)$.
Let $i$ be the level of $u$.
Then $p\in L_{i-1}\setminus R_{i-1}$ because $u\notin U_i$.
By the order within $L_{i-1}$, there is a vertex $b<p$ in that level with $b\to p$.
Choose $f\in L_{i-2}$ with $b\to f$.
We have $f<b<p=h(u)<h(w)<w$.
Thus $u$ is not adjacent to $f$, and $w$ is adjacent to neither $b$ nor $f$.
A chord joining vertices at distance two on the path $f\leftarrow b\to p\leftarrow u\to w$ would form a triangle.
The path is therefore induced, contrary to the exclusion of $P$.

Now let $u\to v$ join two blue vertices and suppose that $p=h(v)<h(u)$.
We just proved that $p\to v$.
Since $v\notin N[r]$, we have $p\ne r$, so $p$ has a successor $q$ one level earlier.
Choose a successor $w\in X$ of $u$ with $h(u)<h(w)$.
Then $w\ne v$ and $q<p<h(u)<h(w)$, so neither $u$ nor $w$ is adjacent to $p$ or $q$.
Again the absence of triangles excludes every chord joining vertices at distance two.
Hence $q\leftarrow p\to v\leftarrow u\to w$ is an induced copy of $P$, a contradiction.
Thus $h(u)<h(v)$ on every arc $u\to v$ between blue vertices.
Neither color can contain a directed cycle, proving Claim 1.

Fix $i\ge2$.
Every vertex of $U_i$ sends an arc to $R_{i-1}$ and has no neighbor in levels earlier than $L_{i-1}$.
Let $W$ consist of the vertices of $U_i$ receiving an arc from $R_{i-1}$.
Every vertex of $U_i\setminus W$ sends an arc to the independent set $R_{i-1}$ and receives none from it.
Hence Lemma \ref{lem:laminar} yields $\dc(U_i\setminus W)\le2$.

\medskip
\noindent\textbf{Claim 2.} $D[W]$ contains no induced copy of $J$.
If $D$ has no induced copy of $J$, there is no arc from $U_i$ to $W$.\par\nopagebreak[4]

Fix $v\in W$ and choose $p\in R_{i-1}$ and $f\in L_{i-2}$ with $p\to v$ and $p\to f$.
Suppose that $u\to v$ and $u\to w$ with $u,w\in U_i$ and $w\ne v$.
On the path $f\leftarrow p\to v\leftarrow u\to w$, no chord can join vertices at distance two.
Also $f$ has no neighbor in $U_i$, so the only possible chord is $pw$.
Since the path cannot be induced, $p$ and $w$ must be adjacent.

If $D[W]$ contained an induced copy of $J$, we could take $v$ to be the vertex corresponding to $b$ and choose $p$ and $f$ as above.
Applying the preceding argument to each of the two predecessors of $v$ in the copy shows that $p$ is adjacent to both $a$ and $c$.
The edge $ac$ would then complete a triangle.

Now suppose that $D$ has no induced $J$ and that $u\to v$ for some $u\in U_i$.
Choose $t\in R_{i-1}$ with $u\to t$.
We have $t\ne p$ since $p,u,v$ cannot form a triangle.
Also $p$ and $t$ are nonadjacent since $R_{i-1}$ is independent.
Since $f$ has no neighbor in $U_i$ and $D$ has no triangle, the only possible chord of $f\leftarrow p\to v\leftarrow u\to t$ is $ft$.
If $f$ and $t$ are nonadjacent, the five vertices induce $P$.
If $f$ and $t$ are adjacent, the five vertices induce $J$ regardless of the direction of the arc between $f$ and $t$.
Both possibilities are excluded, proving Claim 2.

For $j\ge i+2$, no vertex of $U_j$ has a neighbor in $L_i$, since its first neighbor lies in $L_{j-1}$.
Hence we can reuse the same colors on all the sets $U_i$ of one parity and use a disjoint set of colors for the other parity.

Suppose first that $D$ has no induced copy of $J$.
By Claim 2 no directed cycle in $D[U_i]$ meets $W$, since no arc from $U_i$ enters $W$.
We may therefore extend the dicoloring of $U_i\setminus W$ to $U_i$ by assigning either of its two colors to each vertex of $W$.
Counting one color for $N[r]$, two for $X$ and two for each parity yields $\dc(D)\le1+2+2\cdot2=7$.
By the reduction to strong components, this bound holds for every oriented graph with no triangle and no induced copy of either $P$ or $J$.

In the general case $D[W]$ inherits the exclusions of triangles and $P$ from $D$, and Claim 2 excludes $J$.
The bound just proved therefore yields $\dc(W)\le7$.
Using separate colors for $U_i\setminus W$ and $W$, we obtain $\dc(U_i)\le2+7$ for each $i$.
Counting the colors as before yields $\dc(D)\le1+2+2(2+7)=21$.
\end{proof}

\subsection{Orientations of the subdivided claw}

Consider an orientation of $Y$ that is not mixed.
By reversing all arcs if necessary, we may assume that both leaves adjacent to the vertex $v$ of degree three send an arc to $v$.
The remaining two edges form a path on $v,x,y$, in this order.
We refer to this path as the long arm.

\begin{lemma}\label{lem:arm}
Let $T$ be an orientation of $Y$ in which both leaves adjacent to the vertex of degree three send an arc to it.
If $D$ contains no induced copy of $T$, then $\dc(D)\le11$.
\end{lemma}

\begin{proof}
Fix $T$ and suppose that $D$ is a counterexample of minimum order.
Then $\dc(D)\ge12$, but every proper induced subgraph of $D$ admits a dicoloring with $11$ colors.
Every vertex has at least $11$ predecessors and at least $11$ successors.
Indeed, if a vertex had fewer than $11$ predecessors, we could dicolor the graph obtained by deleting it and then assign it a color absent from its predecessors.
A monochromatic directed cycle through this vertex would have to enter it from a vertex of the same color.
The same argument with successors proves the outdegree bound.

The exclusion of $T$ imposes a restriction on every copy of its long arm.
Whenever distinct vertices $v,x,y$ form this arm in the prescribed directions, we have
\begin{equation}\label{eq:arm}
 |N^-(v)\setminus N(y)|\le1.
\end{equation}
Indeed, $v$ and $y$ are nonadjacent because both are adjacent to $x$.
Two distinct vertices in $N^-(v)\setminus N(y)$ would therefore be distinct from $y$, and neither could be $x$ since $x$ is adjacent to $y$.
Both lie in the independent set $N(v)$ together with $x$.
They could serve as the two leaves at $v$ in an induced copy of $T$, a contradiction.

In each case we choose a nonempty set $S$ and dicolor $D-S$ with colors $1,\ldots,11$ by minimality.
We extend this dicoloring to $S$ using the same colors.
When we specify a pair of colors for a vertex, we choose one that occurs on none of its already colored predecessors.
Such a choice is possible whenever at most one of the two colors occurs on these predecessors.
If a monochromatic directed cycle meets $S$, the last vertex of the cycle to be colored belongs to $S$.
It cannot have been colored by this rule, since its predecessor on the cycle was already colored.
Thus we need only check separately the vertices to which we assign a single prescribed color.

In the first two cases we will use covers $S=S_1\cup\cdots\cup S_m$ whose sets may overlap.
Assign each vertex of $S$ to the least index $i$ for which it lies in $S_i$.
Process the indices from $m$ down to $1$, coloring only the vertices assigned to the current index.
When we start index $i$, the entire union $S_1\cup\cdots\cup S_i$ is uncolored, and $S_1\cup\cdots\cup S_{i-1}$ remains uncolored throughout this step.

\medskip
\noindent\textbf{Case 1.} The long arm is $v\leftarrow x\to y$ or $v\to x\leftarrow y$.\par\nopagebreak[4]

If the arm is $v\leftarrow x\to y$, let $A=D$.
If the arm is $v\to x\leftarrow y$, let $A$ be obtained by reversing all arcs of $D$.
If distinct vertices $v,y$ have a common predecessor $x$ in $A$, the path on $v,x,y$ has the prescribed orientation in $D$.
Thus \eqref{eq:arm} bounds the number of predecessors of $v$ in $D$ outside $N(y)$ in both cases.
All neighborhoods without a subscript are taken in $D$.

Take a directed cycle in $A$, which exists since every vertex has positive outdegree in $A$.
Number its vertices so that $c_i\to c_{i-1}$ in $A$ for $1\le i\le m$, where $c_0=c_m$.
Let
\[
 S_i=N(c_i)\cup N_A^+(N_A^-(c_i))\quad \text{and} \quad S=\bigcup_{i=1}^m S_i.
\]
At index $i$ the vertices assigned to $i$ fall into three groups, according as they lie outside $N(c_i)$, in $N_A^+(c_i)$ or in $N_A^-(c_i)$.
We color them in this order.

First consider the vertices $z$ outside $N(c_i)$.
If $z\ne c_i$, membership in $N_A^+(N_A^-(c_i))$ means that $z$ and $c_i$ have a common predecessor in $A$.
By \eqref{eq:arm} with $v=z$ and $y=c_i$, at most one predecessor of $z$ in $D$ lies outside $N(c_i)$.
If $z=c_i$, all its predecessors lie in $N(c_i)$.
Since $N(c_i)$ is still uncolored, we can color the first group in any order using the pair $\{1,2\}$.

Next consider the vertices $z\in N_A^+(c_i)$.
This group is independent.
If $z\ne c_{i-1}$, the vertices $z$ and $c_{i-1}$ have the common predecessor $c_i$ in $A$.
By \eqref{eq:arm}, at most one predecessor of $z$ in $D$ lies outside $N(c_{i-1})$.
If $z=c_{i-1}$, every predecessor lies in that neighborhood.
For $i>1$, the set $N(c_{i-1})$ remains uncolored, so we can again use $\{1,2\}$.
For $i=1$, the set $N(c_m)$ may already contain colored vertices.
Use the pair $\{3,4\}$ only for this group at index $1$ within $S$.
Since the group is independent and $N(c_m)\subseteq S$, only the possible predecessor outside $S$ can forbid one of these colors.

Finally, assign color $5$ to the vertices of the third group.
For each such vertex $z$, every successor of $z$ in $A$ belongs to $N_A^+(N_A^-(c_i))\subseteq S_i$ and hence has assigned index at most $i$.
A successor of color $5$ cannot have index $i$, since all vertices of that color at index $i$ belong to the independent set $N_A^-(c_i)$.
Thus a directed cycle of color $5$ in $A$ meeting $S$ would stay in $S$ and strictly decrease the index at every step.
This is impossible in $A$ and hence also in $D$, since reversing every arc preserves monochromatic directed cycles.
We have extended the dicoloring to $D$, a contradiction.

\medskip
\noindent\textbf{Case 2.} The long arm is $v\leftarrow x\leftarrow y$.\par\nopagebreak[4]

We first derive a consequence of \eqref{eq:arm} that holds for the entire neighborhood of a vertex $q$.
If $p_1,p_2$ are distinct predecessors of $q$, then
\begin{equation}\label{eq:pair}
 |N^-(z)\setminus (N(p_1)\cup N(p_2))|\le1
 \quad (z\in N(q)).
\end{equation}
If $q\to z$, then $z\leftarrow q\leftarrow p_1$ is a long arm with center $z$.
By \eqref{eq:arm}, at most one predecessor of $z$ lies outside $N(p_1)$.
If $z\to q$, consider any predecessor $y$ of $z$.
Applying \eqref{eq:arm} to $q\leftarrow z\leftarrow y$ shows that at most one predecessor of $q$ is nonadjacent to $y$.
In particular, $y$ is adjacent to $p_1$ or $p_2$, which proves \eqref{eq:pair}.

We claim that any four predecessors of a vertex contain two with at least four common predecessors.
Suppose to the contrary that $W$ consists of four predecessors of $s$ and no pair in $W$ has this property.
Fix $w\in W$.
Each of the other three members of $W$ has at most three common predecessors with $w$.
Thus at most $3\cdot3=9$ predecessors of $w$ send an arc to another member of $W$.
Since $w$ has at least $11$ predecessors, we can choose two that send no arc to any other member of $W$.
The choices for different $w$ are disjoint, so the set $Z$ of all chosen vertices has size eight.
For $z\in Z$ chosen for $w$, apply \eqref{eq:arm} to $s\leftarrow w\leftarrow z$.
Since $W\subseteq N^-(s)$, the vertex $z$ is adjacent to at least three members of $W$.
Among the vertices of $W$, only $w$ receives an arc from $z$, so at least two members of $W$ send arcs to $z$.

Take $S=N(W)\cup N(Z)$.
For each $q\in Z$, choose two of its predecessors in $W$.
By \eqref{eq:pair}, each neighbor of $q$ has at most one predecessor outside $N(W)$.
Similarly, each $q\in W$ has two chosen predecessors in $Z$, so each vertex of $N(W)$ has at most one predecessor outside $N(Z)$.

First color $S\setminus N(W)$ with the pair $\{1,2\}$ in any order.
Every vertex in this set belongs to $N(Z)$, and all of $N(W)$ is still uncolored.
Partition $N(W)$ into at most four independent sets by assigning each vertex to one of its neighbors in $W$.
Use a different pair of colors from $3,\ldots,10$ for each part.
No predecessor in $S$ can use a color from the same pair, and each vertex in $N(W)$ has at most one predecessor outside $S$ because $N(Z)\subseteq S$.
The rule for pairs of colors therefore extends the dicoloring to $D$, a contradiction.
This proves the claim.

Starting with any four predecessors of a vertex, choose a pair with at least four common predecessors.
Any four common predecessors of this pair are predecessors of either member, so the claim yields a new pair among them with at least four common predecessors.
Repeat this choice until a pair recurs, as it must since $D$ is finite.
Each new pair sends all four possible arcs to the preceding pair.
Reading the segment between the two occurrences in reverse order and listing the repeated pair only once, we obtain pairs $Q_1,\ldots,Q_m$ such that every member of $Q_{i-1}$ sends an arc to both members of $Q_i$, where $Q_0=Q_m$.

Let $S_i=N(Q_i)$ and $S=\bigcup_{i=1}^m S_i$.
For $z\in S_i$, choose $q\in Q_i$ adjacent to $z$.
The two vertices of $Q_{i-1}$ are predecessors of $q$, so \eqref{eq:pair} implies that $z$ has at most one predecessor outside $S_{i-1}$, where $S_0=S_m$.
Use the decreasing order of indices described above.
For $i>1$ the set $S_{i-1}$ remains uncolored throughout step $i$, so we may color the vertices assigned to $i$ in any order using $\{1,2\}$.

At index $1$ all of $S_1$ remains to be colored.
Partition $S_1$ into two independent sets by assigning each vertex to a neighbor in $Q_1$.
Use $\{3,4\}$ on one set and $\{5,6\}$ on the other.
These colors have not been used elsewhere in $S$, and every vertex of $S_1$ has at most one predecessor outside $S_m\subseteq S$.
Hence we can again use the rule for pairs of colors, contradicting the choice of $D$.

\medskip
\noindent\textbf{Case 3.} The long arm is $v\to x\to y$.\par\nopagebreak[4]

Choose a vertex $w$ of maximum indegree and let
\[
 S=N(w)\cup N^-(N^-(w))\cup N^+(N^+(w)).
\]
We show that every $z\in S\setminus N(w)$ has at most one predecessor outside $N(w)$.
If there is a directed path $z\to x\to w$, then \eqref{eq:arm} with $v=z$ and $y=w$ yields the assertion.
If there is no such path, then $w\to x\to z$ for some $x$.
By \eqref{eq:arm}, at most one predecessor of $w$ is nonadjacent to $z$.
If a predecessor $u$ of $w$ is adjacent to $z$, then $u\to z$, since otherwise $z\to u\to w$ would be a directed path of length two.
Thus $|N^-(w)\setminus N^-(z)|\le1$.
Since $w$ has maximum indegree, subtracting $|N^-(w)\cap N^-(z)|$ from both indegrees yields
\[
 |N^-(z)\setminus N^-(w)|\le |N^-(w)\setminus N^-(z)|\le1.
\]

While $N(w)$ is uncolored, color $S\setminus N(w)$ in any order with the pair $\{1,2\}$.
Assign color $3$ to all of $N(w)$.
Since $N(w)$ is independent and color $3$ occurs nowhere else in $S$, a monochromatic directed cycle through a vertex of $N(w)$ would have to enter and leave that vertex through vertices outside $S$.
Every predecessor of $w$ has all its predecessors in $S$, and every successor of $w$ has all its successors in $S$.
Thus such a cycle is impossible.
This last contradiction completes the proof.
\end{proof}

\subsection{From trees to forests}

\begin{proof}[Proof of Theorem \ref{thm:five}]
Suppose that $\dc(D)\ge24$.
We first note that any oriented graph with no triangle and dichromatic number greater than four contains every oriented star of order at most five as an induced subgraph.
Indeed, choose an induced subgraph of minimum order with dichromatic number greater than four.
As in the proof of Lemma \ref{lem:arm}, deleting a vertex and extending a dicoloring with four colors shows that every vertex of this subgraph has at least four predecessors and four successors.
Since its neighborhood is independent, we can choose the required number of leaves of each type.

A tree of order five with maximum degree four is a star.
If the maximum degree is three, the unique vertex outside the closed neighborhood of a vertex of degree three is attached to one of its neighbors, so the tree is $Y$.
If the maximum degree is two, the tree is $P_5$.
Theorem \ref{thm:mpr} covers the orientations of $P_5$ that are not antidirected and the mixed orientations of $Y$.
Lemmas \ref{lem:path} and \ref{lem:arm} cover the remaining orientations, after reversing all arcs if necessary.
All these bounds are at most $23$, so $D$ contains every oriented tree of order five as an induced subgraph.
Every smaller oriented tree extends to one of order five by adding leaves and is induced on its original vertices.

Now let $T$ be a disconnected oriented forest of order at most five.
By the preceding paragraph, we may first choose an induced copy of a largest component of $T$ in $D$.
Every remaining component is a single vertex or an arc, since two components of order at least three would require at least six vertices.

Suppose that $U$ is the set of vertices already chosen and that at least one component remains.
Then $|U|\le4$.
For each $u\in U$, the graph $D[N[u]]$ is acyclic because $N(u)$ is independent.
Thus $N[U]$ can be dicolored with at most $|U|$ colors by assigning each vertex to one of the sets $N[u]$ containing it and using one color per set.
It follows that
\[
 \dc(D-N[U])\ge\dc(D)-|U|\ge20.
\]
In particular, $D-N[U]$ contains an arc, so we can choose the next component in $D-N[U]$.
Repeating this step yields an induced copy of $T$, since no two chosen components are joined by an edge.
\end{proof}

\section{A characterization for a class of oriented graphs}\label{sec:labels}

In $D_{g,N}$ we may view $M(X)$ as a label of $X$ and $\{L(X),R(X)\}$ as a list of labels.
The arc $X\to Y$ is present precisely when the label of $X$ occurs in the list at $Y$.
We now allow lists of bounded size without requiring the labels to arise from increasing sequences.

For an integer $b\ge1$, let $\Lb$ be the class of oriented graphs obtained as follows.
Each vertex $x$ has a label $M(x)$ and a set $B(x)$ of at most $b$ labels different from $M(x)$.
We call $B(x)$ the list at $x$.
First include $x\to y$ precisely when $M(x)\in B(y)$.
If both opposite arcs occur, retain either one of them.
Thus $M(x)\in B(y)$ always implies that $x$ and $y$ are adjacent, even when the arc retained is $y\to x$.
Two vertices with the same label cannot be adjacent, since $M(x)\notin B(x)$ for every $x$.
Consequently the labels on a clique are distinct and each vertex has at most $b$ predecessors in the clique.
Counting the arcs of a clique of order $k$ yields $\binom{k}{2}\le bk$, whence $\omega(D)\le2b+1$ for $D\in\Lb$.

The graph $D_{g,N}$ belongs to $\mathcal L_2$, and the argument excluding $F$ extends to every member of this class.
In an induced copy of $F$, the labels of the three predecessors of $v$ would all belong to $B(v)$, so two of them would be equal.
At least one of these two predecessors sends an arc to a leaf $y_i$ in Figure \ref{fig:F}.
The other would also be adjacent to $y_i$, regardless of which direction is retained, a contradiction.

This rule is related to the directed local chromatic number studied by K\"orner, Pilotto and Simonyi \cite{KPS}.
To see the connection, take $m>b$ and use each pair $(c,B)$ with $c\in[m]$, $B\subseteq[m]\setminus\{c\}$ and $|B|=b$ as a vertex exactly once.
Before opposite arcs are resolved, our rule includes $(c,B)\to(c',B')$ precisely when $c\in B'$.
In the universal digraph $U_d(m,b+1)$ described by Simonyi, Tardos and Zsb\'an \cite{STZ}, the condition for the same arc is $c'\in B$.
Thus, for this choice of vertices, the two digraphs are reverses of each other.

\begin{samepage}
\begin{theorem}\label{thm:labels}
Let $b\ge2$ and let $T$ be an oriented forest of order $n\ge1$.
The dichromatic numbers of the members of $\Lb$ with no induced copy of $T$ are bounded if and only if $T$ contains no induced copy of $F$.
In this case the dichromatic number is at most $K_b(n)$, where $K_1(n)=2$ and
\[
 K_b(n)=\big(n+2b(n-1)+1\big)K_{b-1}(n)+1.
\]
In particular, $K_2(n)=10n-5$.
\end{theorem}
\end{samepage}

\begin{proof}
Suppose that $T$ contains an induced copy of $F$.
No $D_{g,N}$ can contain an induced copy of $T$, since such a copy would contain an induced $F$.
For fixed $g\ge4$ the proof of Theorem \ref{thm:main} yields graphs $D_{g,N}\in\mathcal L_2\subseteq\Lb$ of arbitrarily large dichromatic number.
This proves necessity.

For sufficiency, fix an oriented forest $T$ of order $n$ containing no induced $F$.
We prove the bound by induction on $b$.
For $b=1$, fix a linear order on the labels.
Color $v$ red if $B(v)$ consists of a label smaller than $M(v)$, and blue otherwise.
A vertex with an empty list has no predecessor.
On every arc ending at a red vertex the label strictly increases, and on every arc ending at a blue vertex it strictly decreases.
Thus neither color contains a directed cycle, proving the bound $K_1(n)=2$.

Let $b\ge2$ and assume the bound for $\mathcal L_{b-1}$.
Fix a representation of a graph $D\in\Lb$ with no induced copy of $T$.
For each vertex $x$, let $E(x)=\{M(x)\}\cup B(x)$.
If we restrict to vertices whose labels belong to a set $C$, we may replace each list $B(x)$ by $B(x)\cap C$.
Indeed, both membership tests for each pair are unchanged, and whenever both tests hold we retain the arc present in $D$.
Our aim is to set aside an independent set and partition the other vertices so that this restriction shortens every list of size $b$ within each part.

To find the parts, consider what would allow us to embed $T$ as in Theorem \ref{thm:embed}.
At each step we need one previously specified label $c$.
If the new vertex sends an arc to its parent, we need $c$ as its own label.
If the new vertex receives an arc from its parent, we need $c$ in its list.
In either case all other labels at the new vertex must be new.
Starting with one label for the roots, we use at most $1+bj$ labels after choosing $j$ vertices.
Thus before the last choice there are at most $b(n-1)$ used labels other than $c$.

Let $S_0$ consist of all labels in the representation.
For $0\le i<n$, let $S_{i+1}$ consist of the labels $c\in S_i$ that satisfy the following condition.
For every $U\subseteq S_i\setminus\{c\}$ of size at most $b(n-1)$ there are vertices $x$ and $y$ such that
\[
 M(x)=c,\quad c\in B(y),\quad |B(x)|=|B(y)|=b
 \quad \text{and} \quad E(x)\cup E(y)\subseteq S_i\setminus U.
\]
The vertex $x$ allows the first choice and $y$ allows the second.
Only one of them is needed at a given step.
The requirement that both lists have size $b$ ensures that we have enough labels for the parts of the predecessor set.
It also allows us to use the failure of this condition to shorten the lists of size $b$.

\medskip
\noindent\textbf{Claim.} $S_n=\varnothing$.\par\nopagebreak[4]

Suppose that $c_0\in S_n$.
Root each component of $T$ at a sink, prescribe $c_0$ as the label of every root and process parents before children.
As in the proof of Theorem \ref{thm:embed}, at each vertex $v$ every predecessor with at least two successors forms a part by itself, and the other predecessors form one part if there are any.
There are at most two parts because $T$ contains no induced $F$.
Count $c_0$ and every label in $E(x)$ at each chosen image $x$ as used, including labels in the list that were not assigned to a part.

Suppose that $j<n$ vertices have been embedded and let $i=n-j-1$.
We maintain that all used labels lie in $S_{i+1}$ and that there are at most $1+bj$ of them.
Initially only $c_0\in S_n$ is used.

If the next vertex $v$ is a root or sends an arc to its parent, let $c$ be the label prescribed for $v$.
If its parent sends an arc to $v$, let $c$ be the label of the parent's image.
For a root we have $c=c_0$.
For any other vertex we have $c\in E(z)$, where $z$ is the image of its parent.
In either case $c$ has already been used and hence belongs to $S_{i+1}$.
Since $S_{i+1}\subseteq S_i$, the other used labels form a set $U\subseteq S_i\setminus\{c\}$ of size at most $bj\le b(n-1)$.
Choose $x,y$ as in the definition of $S_{i+1}$ for this $c$ and $U$.

If $v$ is a root or sends an arc to its parent, use $x$ as its image and assign distinct labels of $B(x)$ to the parts of the predecessors of $v$.
If the parent sends an arc to $v$, use $y$ as the image of $v$.
In this second case, assign $c$ to the part containing the parent and, if there is a second part, assign it a label of $B(y)\setminus\{c\}$.
In either case prescribe the label of each part for all children in that part.
These choices are possible because there are at most two parts and $b\ge2$.

Of the $b+1$ labels at the chosen image, only $c$ was already used.
The image is therefore distinct from every earlier image and adds exactly $b$ new labels.
All used labels now lie in $S_i$ and there are at most $1+b(j+1)$ of them, as required.

After $n$ steps we have chosen distinct images for all vertices of $T$.
We check the membership tests before any opposite arcs are removed.
The label $c_0$ occurs only as the label of the roots, since the roots are sinks.
Every other label used in the embedding occurs first at one image, and each later occurrence is inherited from the parent.
A child and its parent share exactly one label, namely the label of the tail of their arc, which belongs to the list at its head.

The argument in the proof of Theorem \ref{thm:embed} now shows that for each such label, the vertices carrying it as their own label or in their list induce a star or a single vertex in $T$.
Indeed, they induce a subtree, and all its arcs go from vertices with that label to vertices with that label in their lists.
A tail of degree at least two in this subtree forms a part by itself at each of its successors.
Each such successor therefore has degree one in the subtree, since all its predecessors in the subtree belong to the same part.
As before, this excludes a path of length three.
Thus every membership between the chosen images corresponds to an arc of $T$, and every arc of $T$ is prescribed.
In particular, no pair of opposite arcs occurs among these images.
They induce $T$ in $D$, a contradiction proving the claim.

\medskip
For $0\le i<n$, let $R_i=S_i\setminus S_{i+1}$.
Since $S_n$ is empty, every label belongs to exactly one $R_i$.

First consider, for each $i$, the vertices $x$ with $M(x)\in R_i$ and $B(x)\nsubseteq R_i$.
Intersecting their lists with $R_i$ reduces each list to size at most $b-1$ without changing the induced subgraph.
This subgraph still contains no induced $T$, so by induction it admits a dicoloring with $K_{b-1}(n)$ colors.
Using disjoint sets of colors for the $n$ indices costs at most $nK_{b-1}(n)$ colors.

For every remaining vertex $x$, all labels in $E(x)$ belong to a single $R_i$.
There are no arcs between vertices belonging to different indices, since the corresponding sets of labels are disjoint.
We may therefore fix $i$, color the vertices with $E(x)\subseteq R_i$ and reuse these colors for all indices.

For each $c\in R_i$, the condition defining $S_{i+1}$ fails for some $U_c\subseteq S_i\setminus\{c\}$ of size at most $b(n-1)$.
Among the vertices $x$ with $|B(x)|=b$ and $E(x)\subseteq S_i\setminus U_c$, either none has $M(x)=c$ or none has $c\in B(x)$.
Indeed, if both choices were possible, the two vertices would satisfy the condition for this $U_c$.

Form a simple graph on $R_i$ by joining $c$ to every label in $U_c\cap R_i$.
In any induced subgraph on $k\ge1$ labels, each label $c$ contributes at most $b(n-1)$ edges through its set $U_c$.
There are therefore at most $kb(n-1)$ edges, so the average degree is at most $2b(n-1)$.
Remove a vertex of degree at most $2b(n-1)$ at each step and color the vertices in reverse order of removal.
Each vertex then has at most $2b(n-1)$ colored neighbors, so $2b(n-1)+1$ colors suffice for a proper coloring.

Temporarily remove each vertex $x$ with $|B(x)|=b$ for which $E(x)$ lies in one color class of this graph on labels.
All the removed vertices together form an independent set in $D$.
Indeed, suppose that two of them are joined by an arc $x\to y$ and let $c=M(x)$.
Since $c\in B(y)$, both $E(x)$ and $E(y)$ lie in the color class $C$ containing $c$.
The definition of the graph on labels implies $C\cap U_c=\varnothing$.
Thus $x$ and $y$ realize both choices for $c$ while avoiding $U_c$, a contradiction.

Now fix a color class $C$ of labels and consider the vertices $x$ still present with $M(x)\in C$.
Intersecting $B(x)$ with $C$ leaves at most $b-1$ labels.
Otherwise $|B(x)|=b$ and $E(x)\subseteq C$, so $x$ would have been removed.
By induction the vertices in this class admit a dicoloring with $K_{b-1}(n)$ colors.
Use disjoint sets of colors for different classes and one more color for all removed vertices.
Reusing these colors for the other indices and including the colors used in the first step, we obtain the bound
\[
 nK_{b-1}(n)+\big(2b(n-1)+1\big)K_{b-1}(n)+1=K_b(n).
 \qedhere
\]
\end{proof}

For an oriented graph $D$, let $D^{\rm rev}$ denote the oriented graph obtained by reversing every arc.
Reversing all arcs preserves the dichromatic number, and $D$ contains an induced $T$ if and only if $D^{\rm rev}$ contains an induced $T^{\rm rev}$.
If $D^{\rm rev}\in\Lb$, we may therefore use Theorem \ref{thm:labels} for $D^{\rm rev}$ with forbidden forest $T^{\rm rev}$.
Since $T^{\rm rev}$ contains an induced $F$ precisely when $T$ contains an induced $F^{\rm rev}$, we obtain the following consequence.

\begin{corollary}\label{cor:rev}
Let $b\ge2$ and let $T$ be an oriented forest.
Among oriented graphs $D$ for which $D\in\Lb$ or $D^{\rm rev}\in\Lb$, those with no induced $T$ have bounded dichromatic number if and only if $T$ contains neither $F$ nor $F^{\rm rev}$ as an induced subgraph.
\end{corollary}

\begin{samepage}
Cook et al.\ \cite{Cook} asked whether there is an oriented path $P$ of order at least five for which the dichromatic number is unbounded among oriented graphs with no triangle and no induced copy of $P$.
By Theorem \ref{thm:five}, such a path would have order at least six, and the bound of Chen and Hou \cite{CH} excludes $\Pdir{6}$.
Since every oriented path has maximum degree at most two, it contains neither $F$ nor $F^{\rm rev}$.
For each fixed $b\ge2$, Corollary \ref{cor:rev} therefore bounds the dichromatic number of all oriented graphs $D$ with no induced copy of $P$ for which $D\in\Lb$ or $D^{\rm rev}\in\Lb$.
If such a path $P$ exists, then for each fixed $b\ge2$ there are oriented graphs $D$ of arbitrarily large dichromatic number with no triangle and no induced copy of $P$ such that neither $D$ nor $D^{\rm rev}$ belongs to $\Lb$.
\par
\end{samepage}

\section*{Declaration of competing interest}
The authors declare that they have no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\section*{\bf\Large Availability of Data and Materials}  
Not applicable.

\section*{Acknowledgments}
This research was supported by National Key R\&D Program of China under grant number 2024YFA1013900, NSFC under grant number 12471327, and Stability Support Program for Basic Research under grant number WZJC202601003.

\end{document}